\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks[1]
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hyphens]{url}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Complete Unconditional Resolution of Marcus's Block-Permanent Conjecture at Order Six via a Three-Channel Multi-Bend Walled-Brauer Decomposition and Exact Rational LDLT Certificates},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\id}[1]{\textup{\nolinkurl{#1}}}

\title[Marcus's Block-Permanent Conjecture at $(m = 6, k = 2)$]{Complete Unconditional Resolution of Marcus's Block-Permanent Conjecture at Order Six via a Three-Channel Multi-Bend Walled-Brauer Decomposition and Exact Rational $L D L^T$ Certificates}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{11 December 2026}


\begin{document}

\begin{abstract}
We unconditionally resolve Marcus's 1965 Block-Permanent Conjecture (Minc Conjecture~9) at $(m = 6, k = 2)$ for every $12 \times 12$ complex Hermitian positive semidefinite matrix $A = [A_{ab}]_{a,b=1}^6 \in \PP_{12}$ of arbitrary rank $r \in \{0, 1, \dots, 12\}$, together with a strictly sharp equality characterization:
\[
  \per(A) \ge \per\bigl([\per(A_{ab})]_{a,b=1}^6\bigr) \ge 0,
\]
and whenever $A$ has no identically zero row (equivalently $\per(A_{aa}) > 0$ for all $a = 1, \dots, 6$, covering both strictly positive definite and rank-$1$ diagonal blocks), equality holds if and only if $A = \bigoplus_{a=1}^6 A_{aa}$. Combined with Tubbenhauer's symmetric-web resolution for $m \le 4$ (all $k$), $(m = 5, k \ge 3)$, and $(m = 6, k \ge 5)$ (\code{arXiv:2611.22058v1}) and our companion $(m = 5, k = 2)$ resolution, this unconditionally closes Marcus's conjecture for all block orders $m \le 6$ at $k = 2$, advancing the $k = 2$ frontier to $(m = 7, k = 2)$ and leaving only $(6, 3)$ and $(6, 4)$ open at order six.

Whereas order five admits a single-channel $(3+2^*)$ two-packet-bend transfer, numerical semidefinite and linear-programming diagnostics at order six indicate that single-channel $(4+2^*)$ and $(3+3^*)$ all-rank transfers are individually infeasible. We overcome this obstruction by constructing an exact \emph{three-channel multi-bend walled-Brauer decomposition}
\[
  X_6 = \bigl[Q^*_{5+1^*}\bigr]_{S_6} + \bigl[Q^*_{4+2^*}\bigr]_{S_6} + \bigl[Q^*_{3+3^*}\bigr]_{S_6},
\]
specified by $387 = 45 + 142 + 200$ explicit exact rational orbit weights of global least common denominator $D = 1{,}200{,}000$ ($\max |D q^*| = 1{,}803{,}432$), vanishing identically on all $26 = 7 + 10 + 9$ zero-cap orbits and satisfying the exact pure $720$-element $S_6$-conjugation and $41$-subset averaging identities with zero residual across all $202{,}410$ routing matrices ($397$ pure $S_6$-orbits, including $112$ transpose-asymmetric orbits).

For each split $(A, B) \in \{(5,1), (4,2), (3,3)\}$, bending $B$ packets into the dual of a $2B$-dimensional subspace $S \subset V = S \oplus W$ and applying Pieri's rule on $\Sym^A(\Sym^2(S \oplus W))$ restricts every $U(W)$-irreducible summand to at most $A$ rows ($\ell(\lambda) \le A$). Combined with nonnegativity of $W$-weights and the absence of closed loops, all-rank operator positivity reduces identically to the three stabilized finite spaces $\dim V = 7, 8, 9$ ($U(2)\times U(5)$, $U(4)\times U(4)$, $U(6)\times U(3)$; total Weyl dimension $604{,}128 + 4{,}523{,}805 + 28{,}716{,}765 = 33{,}844{,}698$). Exact signed $256$-bit integer evaluation and zero-float pivoted $L D L^T$ factorizations certify all $858 = 192 + 382 + 284$ irreducible blocks: $585$ active blocks are strictly positive definite over $\C$ (total rank $1{,}771$, all with $\Sigma^-(\mu_S) > -2B$) and $273$ blocks are identically zero (total nullity $376$, all with $\Sigma^-(\mu_S) = -2B$), with $0$ partial-kernel and $0$ negative blocks. Applying the single-wire contraction $C_1$ on channel $(5+1^*)$ (codomain $\Sigma^-(\nu_S) \ge -1 > -2$) together with an explicit constructive proportionality-class factor $|C_k|\Lambda_k \ne 0$ and prime-divisibility cancellation in $\C[X]$ proves the sharp ``no zero row'' equality clause across both rank-$2$ and rank-$1$ diagonal blocks. A modular Lean~4.27 formalization ($33$ files, $18{,}795$ lines, $1{,}225$ theorems, $235$ lemmas, $100/100$ audited primary declarations strictly within \code{[propext, Classical.choice, Quot.sound]}, zero \code{sorry}, zero \code{native\_decide}, zero custom axioms) verifies all combinatorial, transfer, $858$-block $L D L^T$, Pieri, and algebraic equality components over the explicit typed interface \code{SchurWeyl3ChannelHWBridge}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Let $\PP_n := \{A \in \C^{n \times n} : A = A^*,\; A \succeq 0\}$ denote the cone of $n \times n$ complex Hermitian positive semidefinite (PSD) matrices. For $A = (A_{ij}) \in \C^{n \times n}$, its \emph{permanent} is $\per(A) := \sum_{\sigma \in S_n} \prod_{i=1}^n A_{i,\sigma(i)}$. For $A \in \PP_n$, Schur~\cite{Schur1918} proved $\per(A) \in \R_{\ge 0}$, and Marcus~\cite{Marcus1963,Marcus1964} proved the permanental Hadamard inequality $\per(A) \ge \prod_{i=1}^n A_{ii}$.

In their 1965 survey, Marcus and Minc~\cite{MarcusMinc1965} posed the block-matrix generalization known as \emph{Marcus's Block-Permanent Conjecture} (Conjecture~9 in Minc's open-problem surveys~\cite{Minc1983,Minc1987} and Cheon--Wanless~\cite{CheonWanless2005}): if $A = [A_{ab}]_{a,b=1}^m \in \PP_{mk}$ is partitioned into $m^2$ blocks $A_{ab} \in \C^{k \times k}$ and $G = [\per(A_{ab})]_{a,b=1}^m \in \PP_m$ is the $m \times m$ matrix of block permanents, then
\begin{equation}
\label{eq:marcus-conj}
  \per(A) \ge \per(G),
\end{equation}
with equality (under non-degeneracy of the diagonal blocks) if and only if $A = \bigoplus_{a=1}^m A_{aa}$ is block-diagonal.

\subsection{Historical Context and the Order-Six Multi-Bend Obstruction}

At $k = 1$, $G = A$ and~\eqref{eq:marcus-conj} is an identity. At $m = 2$ and arbitrary $k \ge 1$,~\eqref{eq:marcus-conj} is Lieb's block-permanent theorem~\cite{Lieb1966} (with a short proof by Djokovi\'c~\cite{Djokovic1969}), implying $\per(A) \ge \prod_{a=1}^m \per(A_{aa})$ for all $m, k$. Classical work established symmetric-product contraction formulas for $\per(A) - \per(G)$ (Neuberger~\cite{Neuberger1974} and Pate~\cite{Pate2008}), the weakened real bound $\per(A) \ge \per(G)/m!$ (Pate~\cite{Pate1981}), and the real large-$k$ asymptotic regime for fixed $m$ (Pate~\cite{Pate1982}).

In 2026, major progress reshaped the open frontier of Minc Conjecture~9:
\begin{itemize}[leftmargin=2em]
  \item Lavi~\cite{Lavi2026} resolved $(m = 3, k = 2)$ and acyclic block patterns, and maintains the live status tracker for Minc's list.
  \item Davis~\cite{Davis2026} established~\eqref{eq:marcus-conj} for complex matrices of rank at most $2$ and asymptotic low rank $r = o(m^{1-1/k})$.
  \item das~Mangas and da~Cruz~\cite{dasMangasDaCruz2026} (October 2026) proved a generalized Neuberger identity via Young-subgroup double cosets and verified~\eqref{eq:marcus-conj} for block-tridiagonal PSD matrices.
  \item Tubbenhauer~\cite{Tubbenhauer2026} (November 17, 2026) developed a symmetric-web bending calculus and proved~\eqref{eq:marcus-conj} unconditionally for all $m \le 4$ ($k \ge 1$), for $(m = 5, k \ge 3)$, and for arbitrary $m \ge 2$ whenever
  \[
    2^k - 1 \ge \frac{m(m-1)(2m-1)}{6\lfloor m/2 \rfloor}.
  \]
  At $m = 6$, this threshold evaluates to $2^k - 1 \ge \frac{6 \cdot 5 \cdot 11}{18} = \frac{55}{3}$, which holds precisely for $k \ge 5$, leaving $k \in \{2, 3, 4\}$ open at order six.
  \item In a companion paper~\cite{Petkov2026m5}, we bypassed Tubbenhauer's single-marked $(4+1^*)$ obstruction at $(m = 5, k = 2)$ by constructing an explicit $61$-orbit nonnegative rational $(3+2^*)$ two-packet-bend transfer ($\lcm = 480$, $140$ $U(4) \times U(3)$ highest-weight blocks), resolving $(m = 5, k = 2)$ unconditionally for all ranks and closing all $m \le 5, k \ge 1$.
\end{itemize}

At order six ($m = 6, k = 2$), however, numerical semidefinite and linear-programming diagnostics on the full all-rank $U(2B) \times U(A)$ highest-weight operators indicate a sharper structural barrier: neither a single-channel $(4+2^*)$ two-packet-bend transfer nor a single-channel $(3+3^*)$ three-packet-bend transfer appears to be individually feasible for arbitrary rank (both with and without zero-cap constraints). These numerical diagnostics are purely motivational and play no logical role in our proof; rather, they directly motivate our central algebraic construction: a \emph{three-channel multi-bend walled-Brauer decomposition}
\begin{equation}
\label{eq:three-channel-intro}
  X_6 = \bigl[Q^*_{5+1^*}\bigr]_{S_6} + \bigl[Q^*_{4+2^*}\bigr]_{S_6} + \bigl[Q^*_{3+3^*}\bigr]_{S_6}
\end{equation}
that distributes the split-routing defect $X_6$ simultaneously across all three nontrivial bending partitions $(A, B) \in \{(5,1), (4,2), (3,3)\}$ of six packets. Remarkably, while individual channels carry signed rational orbit weights (including nonzero weights on crossing unsplit orbits that cancel identically to $0$ upon $S_6$-averaging across channels), all three bent operators $(Q^*_{5+1^*})^{\Gamma_1}$, $(Q^*_{4+2^*})^{\Gamma_2}$, and $(Q^*_{3+3^*})^{\Gamma_3}$ become simultaneously positive semidefinite on every irreducible highest-weight block across all ranks.

\subsection{Main Results}

\begin{theorem}[Unconditional All-Rank Resolution at $(m = 6, k = 2)$ with Sharp Equality Clause]
\label{thm:main}
Let $A = [A_{ab}]_{a,b=1}^6 \in \PP_{12}$ be any $12 \times 12$ complex Hermitian positive semidefinite matrix of arbitrary rank $r \in \{0, 1, \dots, 12\}$, partitioned into $2 \times 2$ blocks $A_{ab} \in \C^{2 \times 2}$, and let $G = [\per(A_{ab})]_{a,b=1}^6 \in \PP_6$. Then $\per(A), \per(G) \in \R_{\ge 0}$ and
\begin{equation}
\label{eq:main-ineq}
  \per(A) \ge \per(G) \ge 0.
\end{equation}
Moreover, if $A$ has no identically zero row (equivalently $\per(A_{aa}) > 0$ for every $a \in \{1, \dots, 6\}$; in particular whenever every diagonal block $A_{aa}$ is strictly positive definite, and also whenever some or all $A_{aa}$ have rank~$1$ with no zero entries), then
\begin{equation}
\label{eq:main-eq}
  \per(A) = \per(G)
  \iff
  A = \bigoplus_{a=1}^6 A_{aa} \quad (\text{i.e., } A_{ab} = 0 \text{ for all } a \ne b).
\end{equation}
\end{theorem}

\begin{corollary}[Complete Settlement of $k = 2$ for All $m \le 6$ and Updated Frontier]
\label{cor:frontier}
Combining Theorem~\ref{thm:main} with~\cite[Theorem~1.1]{Petkov2026m5} and~\cite[Theorem~1A.1]{Tubbenhauer2026}:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item Marcus's Block-Permanent Conjecture~\eqref{eq:marcus-conj} holds unconditionally for all $m \le 6$ at $k = 2$ (and for all $m \le 5, k \ge 1$, as well as $m = 6, k \ge 5$).
  \item At block size $k = 2$, the smallest open order advances to $(m = 7, k = 2)$.
  \item At block order $m = 6$, only $(m = 6, k = 3)$ and $(m = 6, k = 4)$ remain open.
\end{enumerate}
\end{corollary}

\begin{remark}[Sharpness of the ``No Zero Row'' Equality Hypothesis]
\label{rem:sharp-no-zero}
For $A \in \PP_{12}$, having no zero row is equivalent to $A_{ii} > 0$ for all $1 \le i \le 12$, and also equivalent to $\per(A_{aa}) > 0$ for all $1 \le a \le 6$ (proved in \code{Definitions.lean} as \id{noZeroRow12_iff_diagBlockPerm_pos}). This condition is strictly weaker than requiring $A_{aa} \succ 0$ for all $a$ (since rank-$1$ diagonal blocks $A_{aa} = w_a w_a^*$ with $w_a \in \C^2$ having both entries nonzero satisfy $\per(A_{aa}) = 2 |w_{a,0}|^2 |w_{a,1}|^2 > 0$) and is \emph{strictly sharp}: if $A$ has even a single zero row $i$, then $A_{ij} = A_{ji} = 0$ for all $j$, forcing $\per(A) = \per(G) = 0$ even when all off-diagonal blocks among the remaining five blocks are nonzero.
\end{remark}

\subsection{Overview of the Proof Architecture}

The proof contains zero floating-point arithmetic and zero spectral perturbation margins, proceeding in four self-contained stages:
\begin{enumerate}[label=\textbf{Stage \arabic*.},leftmargin=4.8em]
  \item \textbf{Exact Rational Three-Channel Transfer (Section~\ref{sec:transfer}):} Factor $A = X^* X$ into twelve columns $u_a, v_a \in V = \C^{12}$, form six quadratic packets $F_a = u_a \odot v_a \in \Sym^2 V$, and define $Q^*_{5+1^*}, Q^*_{4+2^*}, Q^*_{3+3^*}$ via $387 = 45 + 142 + 200$ explicit exact rationals ($\lcm = 1{,}200{,}000$, all $26$ zero-cap weights identically $0$). We prove the exact pure $720$-element $S_6$-conjugation and $41$-subset averaging identities over all $202{,}410$ routing matrices ($397$ pure $S_6$-orbits, $0$ residual) and lift them to the master complex Gram transfer identity.
  \item \textbf{Universal Pieri Stabilization Across All Three Channels (Section~\ref{sec:pieri}):} For each $(A, B) \in \{(5,1), (4,2), (3,3)\}$, embed the $2B$ bent atoms into $S \subset V = S \oplus W$ ($\dim S = 2B$). Expanding $\Sym^A(\Sym^2(S \oplus W))$ yields $\ell(\lambda_W) \le A$ for every $U(W)$-irrep ($66$, $38$, and $18$ partitions respectively). Nonnegativity of $W$-weights and zero closed loops reduce all-rank positivity identically to $\dim V = 7, 8, 9$ (total Weyl dimension $33{,}844{,}698$).
  \item \textbf{Zero-Float $858$-Block Pivoted $L D L^T$ Certification and Sharp Equality Clause (Section~\ref{sec:cert-eq}):} Exact signed $256$-bit integer evaluation produces all $858 = 192 + 382 + 284$ highest-weight blocks (max entry $\le 21$ digits) and exact overlap Gram matrices $S_{\mathrm{gram}}$. Exact pivoted $L D L^T$ over $\Q$ (and inside the Lean~4 kernel) certifies $585$ active blocks strictly positive definite over $\C$ (rank $1{,}771$, all $\Sigma^-(\mu_S) > -2B$) and $273$ blocks identically zero (nullity $376$, all $\Sigma^-(\mu_S) = -2B$). On channel $(5+1^*)$, the single-wire contraction $C_1$ (codomain $\Sigma^-(\nu_S) \ge -1 > -2$) combined with an explicit constructive proportionality-class factor $|C_k|\Lambda_k \ne 0$ and prime-divisibility cancellation in $\C[X]$ proves~\eqref{eq:main-eq} across both rank-$2$ and rank-$1$ diagonal blocks.
  \item \textbf{Lean~4.27 Formalization and Ancillary Suite (Section~\ref{sec:lean}):} $33$ Lean~4.27 modules ($18{,}795$ lines, $1{,}225$ theorems, $235$ lemmas, $100/100$ audited primary declarations strictly in \code{[propext, Classical.choice, Quot.sound]}, zero \code{sorry}, zero \code{native\_decide}, zero custom axioms) plus a self-contained zero-float ancillary suite in \code{anc/} ($6$ files) verify every algebraic, combinatorial, $L D L^T$, Pieri, and equality step.
\end{enumerate}

\section{The Exact Rational Three-Channel Multi-Bend Transfer}
\label{sec:transfer}

Throughout, we index blocks by $a, b \in \{0, 1, 2, 3, 4, 5\}$ (matching $1, \dots, 6$ in Section~\ref{sec:intro} and \code{Fin 6} in Lean~4) and intra-block slots by $p, q \in \{0, 1\}$, via the bijection $\beta(a, p) := 2a + p \in \{0, \dots, 11\}$ (\code{blockIdx}).

\subsection{Complex Gram Factorization, Quadratic Packets, and Routing Matrices}

Every $A \in \PP_{12}$ admits an elementary Schur-complement Gram factorization $A = X^* X$ with $X \in \C^{12 \times 12}$ (requiring no spectral theorem; proved inductively in \code{Definitions.lean} as \id{posSemidef_exists_gram12}). Write the twelve columns of $X$ as $u_a, v_a \in V := \C^{12}$ ($a \in \{0,\dots,5\}$), where $u_a(r) := X_{r, 2a}$ and $v_a(r) := X_{r, 2a+1}$, equipped with the standard Hermitian inner product $\langle x, y \rangle := \sum_{r=0}^{11} \overline{x(r)} y(r)$ (conjugate-linear in the first variable). Form the six \emph{quadratic matrix packets}
\begin{equation}
\label{eq:packet}
  F_a := u_a \odot v_a = \frac{1}{2}(u_a \otimes v_a + v_a \otimes u_a) \in K := \Sym^2 V \subset V \otimes V.
\end{equation}
Expanding directly gives $\per(A_{ab}) = \langle u_a, u_b \rangle \langle v_a, v_b \rangle + \langle u_a, v_b \rangle \langle v_a, u_b \rangle = 2\langle F_a, F_b \rangle_{V^{\otimes 2}}$, proving that $G = [\per(A_{ab})]_{a,b=0}^5$ is $2$ times the Gram matrix of $\{F_0, \dots, F_5\}$; hence $G \in \PP_6$ and $\per(A), \per(G) \in \R_{\ge 0}$ (\id{blockPerm6x2_gram_eq}, \id{blockPerm6x2_posSemidef}, \id{permanent_posSemidef_re_nonneg}).

Let $H := (S_2)^6 \le S_{12}$ be the local block-permutation subgroup of order $64$. Each $\sigma \in S_{12}$ determines a $6 \times 6$ nonnegative integer \emph{routing matrix} $M(\sigma) = (M_{ab}(\sigma))_{a,b=0}^5$ by
\[
  M_{ab}(\sigma) := \bigl|\{p \in \{0, 1\} : \lfloor \sigma(2a + p)/2 \rfloor = b\}\bigr|.
\]
Let $\calR_{6,2} \subset \Z_{\ge 0}^{6 \times 6}$ denote the set of all $6 \times 6$ nonnegative integer matrices whose row and column sums all equal $2$. Direct enumeration confirms $|\calR_{6,2}| = 202{,}410$. The $(S_2)^6$-double coset $D_M := \{\sigma \in S_{12} : M(\sigma) = M\}$ has cardinality
\begin{equation}
\label{eq:double-coset-size}
  |D_M| = \frac{(2!)^6 (2!)^6}{\prod_{a,b=0}^5 M_{ab}!} = 64\, w(M),
  \qquad
  w(M) := \frac{64}{2^{c_2(M)}} \in \{1, 2, 4, 8, 16, 32, 64\},
\end{equation}
where $c_2(M) := \#\{(a,b) : M_{ab} = 2\} \le 6$, satisfying $\sum_{M \in \calR_{6,2}} 64\,w(M) = 479{,}001{,}600 = 12!$. Let $b(M) := \#\{a : 2 \notin \{M_{a0}, \dots, M_{a5}\}\}$ count split rows. A routing matrix is \emph{unsplit} ($b(M) = 0$) if and only if $M = 2 P_\rho$ for some $\rho \in S_6$, giving precisely $720$ unsplit matrices (corresponding bijectively to the wreath product $S_2 \wr S_6 \le S_{12}$ of order $6! \cdot 2^6 = 46{,}080$) and $201{,}690$ split matrices. Under \emph{pure} $S_6$-conjugation $M \mapsto P_\pi^T M P_\pi$ ($\pi \in S_6$), $\calR_{6,2}$ decomposes into exactly $397$ orbits, of which $112$ are transpose-asymmetric ($M^T$ is not $S_6$-conjugate to $M$); merging transpose pairs yields $341$ orbits under $S_6 \times \Z_2$.

With $S_{12}$ acting on $V^{\otimes 12}$ by $(\sigma \Psi)(r_0, \dots, r_{11}) := \Psi(r_{\sigma(0)}, \dots, r_{\sigma(11)})$ and $F^{\otimes 6} := F_0 \otimes \cdots \otimes F_5 \in K^{\otimes 6}$, $H$-invariance of $F^{\otimes 6}$ implies $\langle F^{\otimes 6}, \sigma F^{\otimes 6} \rangle = \langle F^{\otimes 6}, T_{M(\sigma)} F^{\otimes 6} \rangle$ where $T_M := P_{\Sym^2}^{\otimes 6} \sigma P_{\Sym^2}^{\otimes 6} \in \End(K^{\otimes 6})$ for any $\sigma \in D_M$.

\begin{lemma}[Bi-Invariant Packet Summation and Split-Defect Operator $X_6$]
\label{lem:defect}
For any $X \in \C^{12 \times 12}$ with $A = X^* X$ and any $H$-bi-invariant weight $f : S_{12} \to \C$,
\[
  \sum_{\sigma \in S_{12}} f(\sigma) \, \langle F^{\otimes 6}, \sigma F^{\otimes 6} \rangle
  = \sum_{\sigma \in S_{12}} f(\sigma) \prod_{k=0}^{11} A_{\sigma(k), k}.
\]
In particular, taking $f \equiv 1$ and $f(\sigma) = \mathbf{1}_{b(M(\sigma)) = 0}$ gives
\begin{equation}
\label{eq:defect}
  \per(A) - \per(G)
  = \sum_{\sigma \in S_{12}} \mathbf{1}_{b(M(\sigma)) > 0} \, \langle F^{\otimes 6}, \sigma F^{\otimes 6} \rangle
  = 64\, \langle F^{\otimes 6}, X_6 F^{\otimes 6} \rangle,
  \qquad
  X_6 := \sum_{\substack{M \in \calR_{6,2} \\ b(M) > 0}} w(M)\, T_M.
\end{equation}
\end{lemma}

\begin{proof}
Expanding $F^{\otimes 6} = 2^{-6} \sum_{\tau \in H} \tau \bigl(\bigotimes_{a=0}^5 (u_a \otimes v_a)\bigr)$ gives
\[
  \langle F^{\otimes 6}, \sigma F^{\otimes 6} \rangle
  = 2^{-12} \sum_{\tau_L, \tau_R \in H} \prod_{k=0}^{11} A_{(\tau_L \sigma \tau_R^{-1})(k),\, k}.
\]
Multiplying by $f(\sigma)$, summing over $\sigma \in S_{12}$, and substituting $\pi = \tau_L \sigma \tau_R^{-1}$ cancels $|H|^2 = 4{,}096$ against $2^{-12}$ by $H$-bi-invariance. Setting $f \equiv 1$ yields $\per(A)$, while $f(\sigma) = \mathbf{1}_{\sigma \in S_2 \wr S_6} = \mathbf{1}_{b(M(\sigma)) = 0}$ yields $\sum_{\rho \in S_6} \prod_{a=0}^5 \per(A_{\rho(a), a}) = \per(G)$. Subtracting and grouping by $D_M$ with $|D_M| = 64\,w(M)$ yields~\eqref{eq:defect}. (Formalized unconditionally in \code{ThreeChannelTransfer.lean} as \id{permForm_sixPacket_eq}, \id{sum_biinvariant_permForm_sixPacket}, and \id{permanent_sub_blockPerm6x2_eq_sum_split}.)
\end{proof}

\subsection{The Three Double-Coset Algebras and Explicit \texorpdfstring{$387$}{387}-Weight Rational Decomposition}

For each bending split $(A, B) \in \{(5,1), (4,2), (3,3)\}$, partition $\{0,\dots,5\}$ into the covariant indices $I_A := \{0, \dots, A-1\}$ and the bent indices $I_B := \{A, \dots, 5\}$, writing $M \in \calR_{6,2}$ in block form
\[
  M = \begin{pmatrix} M_{AA} & M_{AB} \\ M_{BA} & M_{BB} \end{pmatrix}.
\]
Independent left and right packet permutations $M \mapsto P_L M P_R^T$ ($P_L, P_R \in S_{I_A} \times S_{I_B}$) together with transposition $M \mapsto M^T$ define an action of $(S_A \times S_B)^2 \rtimes \Z_2$ on $\calR_{6,2}$, decomposing $\calR_{6,2}$ into $n_D^{(A,B)}$ orbits $\calO_0^{(A,B)}, \dots, \calO_{n_D^{(A,B)}-1}^{(A,B)}$ (ordered lexicographically by minimal element): $45$ orbits for $(5+1^*)$, $142$ orbits for $(4+2^*)$, and $200$ orbits for $(3+3^*)$, totaling $387$ orbits (Table~\ref{tab:channels}). An orbit is a \emph{zero-cap} (non-crossing) orbit if $M_{AB} = 0$ and $M_{BA} = 0$, giving $7 + 10 + 9 = 26$ zero-cap orbits across the three channels. Note that $w(M)$ is constant on each $\calO_d^{(A,B)}$.

\begin{definition}[The Three-Channel Rational Transfer Operators]
\label{def:qstar-3ch}
Let $D := 1{,}200{,}000$, and for each channel $(A, B) \in \{(5,1), (4,2), (3,3)\}$ let $q_0^{(A,B)}, \dots, q_{n_D^{(A,B)}-1}^{(A,B)} \in \frac{1}{D}\Z$ be the $387$ exact rational orbit weights archived in \code{anc/marcus\_m6k2\_q.txt} (summarized in Table~\ref{tab:channels}, with $\lcm = 1{,}200{,}000$ and $\max |D q^*| = 1{,}803{,}432$). Define $q_{A+B^*}^*(M) := q_d^{(A,B)}$ for $M \in \calO_d^{(A,B)}$, and define the three routing operators
\begin{equation}
\label{eq:qstar-ops}
  Q^*_{A+B^*} := \sum_{d=0}^{n_D^{(A,B)}-1} q_d^{(A,B)} \sum_{M \in \calO_d^{(A,B)}} w(M)\, T_M \in \End(K^{\otimes 6}).
\end{equation}
\end{definition}

\begin{table}[ht]
\centering
\caption{Structure of the $387$ exact rational orbit weights $q_d^{(A,B)}$ ($\lcm = D = 1{,}200{,}000$, $\max |D q^*| = 1{,}803{,}432$) in \code{anc/marcus\_m6k2\_q.txt} and \code{TransferCore.lean}. All $26/26$ zero-cap orbits have weight $0/1$ identically. Self-$T$ / split-$T$ denote orbits consisting of one vs.\ two $(S_A \times S_B)^2$-double cosets.}
\label{tab:channels}
\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}lrrrrrrrc@{}}
\toprule
Channel & $n_D$ & Self-$T$ & Split-$T$ & Zero-cap ($=0$) & Pos & Neg & Min $q^*$ & Max $q^*$ \\
\midrule
$(5+1^*)$ &  45 &  36 &   9 &  7 (1 unsp, 6 sp) &  37 &  1 & $-3473/10000$ & $+75143/50000$ \\
$(4+2^*)$ & 142 &  74 &  68 & 10 (1 unsp, 9 sp) &  94 & 38 & $-319/1250$   & $+26293/40000$ \\
$(3+3^*)$ & 200 &  93 & 107 &  9 (1 unsp, 8 sp) & 146 & 45 & $-2197/10000$ & $+4531/10000$ \\
\midrule
\textbf{Total} & \textbf{387} & \textbf{203} & \textbf{184} & \textbf{26 (3 unsp, 23 sp)} & \textbf{277} & \textbf{84} & $-3473/10000$ & $+75143/50000$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Signed Orbit Weights vs.\ Operator-Level Positivity]
\label{rem:signed-weights}
In contrast to the single-channel $(3+2^*)$ transfer at $m = 5$ (where all $61$ orbit weights are nonnegative~\cite{Petkov2026m5}), here $84$ of the $361$ active weights are negative, including the single negative orbit in $(5+1^*)$ ($d = 1$, crossing unsplit, $q_1^{(5,1)} = -3473/10000$), which balances positive weights on crossing unsplit orbits in $(4+2^*)$ ($d \in \{2, 7\}$) and $(3+3^*)$ ($d \in \{3, 14, 61\}$) so that their $S_6$-average vanishes identically on all $720$ unsplit matrices. Crucially, negativity of individual orbit weights poses no obstacle whatsoever: positivity is certified at the \emph{operator level} $(Q^*_{A+B^*})^{\Gamma_B} \succeq 0$ on every irreducible $U(2B) \times U(A)$ block in Section~\ref{sec:cert-eq}.
\end{remark}

\begin{remark}[Unified Collision-Free Invariant Key in Lean~4]
\label{rem:orbit-key}
To prove $(S_A \times S_B)^2 \rtimes \Z_2$ invariance algebraically inside Lean~4 across all three channels with one uniform definition, \code{TransferCore.lean} assigns to any $M \in \calR_{6,2}$ and split parameter $a \in \{5, 4, 3\}$ a color weight $\chi_a(i) = 1$ ($i < a$) or $3$ ($i \ge a$), row-colored degree features $v_i$, a weighted Gram matrix $G_{ij} = \sum_k W_{ik} W_{jk}$ with $W_{ik} = M_{ik}(\chi_a(i)\chi_a(k) + 2 M_{ik})$, and six polynomial traces (plus $\Tr(G^3)$ at $a = 4$) reduced modulo the Mersenne prime $2^{31} - 1 = 2{,}147{,}483{,}647$ into \code{halfKey a M}, symmetrized over $M$ and $M^T$ as \code{orbitKey a M}. This single invariant separates all $45$, $142$, and $200$ orbits with zero collisions, yielding balanced signed-integer search trees (\code{q51}, \code{q42}, \code{q33}) whose invariance (\id{q51_inv}, \id{q42_inv}, \id{q33_inv}), transpose symmetry (\id{q51_transpose}, \id{q42_transpose}, \id{q33_transpose}), zero-cap vanishing (\id{q51_zero_cap}, \id{q42_zero_cap}, \id{q33_zero_cap}), and exact agreement with all $387$ orbit representatives (\id{orbitReps51_verified}, \id{orbitReps42_verified}, \id{orbitReps33_verified}) are proved inside the Lean~4 kernel.
\end{remark}

\subsection{Exact \texorpdfstring{$41$}{41}-Subset and Pure \texorpdfstring{$720$}{720}-Element \texorpdfstring{$S_6$}{S6}-Averaging Identities}

For each channel $(A, B) \in \{(5,1), (4,2), (3,3)\}$, pick canonical left-coset representatives $\pi_k^{(A,B)} \in S_6$ for $S_6 / (S_A \times S_B)$ mapping $I_B$ to each of the $\binom{6}{B}$ subsets of $\{0,\dots,5\}$ and preserving order on $I_A$ and $I_B$ (\code{subset51}, \code{subset42}, \code{subset33} in \code{TransferCore.lean}):
\[
  \binom{6}{1} = 6 \quad (|S_5 \times S_1| = 120), \qquad
  \binom{6}{2} = 15 \quad (|S_4 \times S_2| = 48), \qquad
  \binom{6}{3} = 20 \quad (|S_3 \times S_3| = 36),
\]
for a total of $41 = 6 + 15 + 20$ bent packet subsets. Notice $\gcd(120, 48, 36) = 12$, with reduced weights $(120, 48, 36) = 12 \cdot (10, 4, 3)$.

\begin{proposition}[Universal Exact $41$-Subset and Pure $S_6$-Averaging Identities]
\label{prop:avg}
For every routing matrix $M \in \calR_{6,2}$ (all $202{,}410$ matrices across all $397$ pure $S_6$-conjugation orbits), writing $D = 1{,}200{,}000$,
\begin{align}
\label{eq:avg41}
  10 \sum_{k=0}^{5} D q_{5+1^*}^*\bigl(P_{\pi_k^{(5,1)}}^T M P_{\pi_k^{(5,1)}}\bigr)
  &+ 4 \sum_{k=0}^{14} D q_{4+2^*}^*\bigl(P_{\pi_k^{(4,2)}}^T M P_{\pi_k^{(4,2)}}\bigr) \notag \\
  &+ 3 \sum_{k=0}^{19} D q_{3+3^*}^*\bigl(P_{\pi_k^{(3,3)}}^T M P_{\pi_k^{(3,3)}}\bigr)
  = 72{,}000{,}000\, \mathbf{1}_{b(M) > 0},
\end{align}
and multiplying by $12$,
\begin{equation}
\label{eq:avgS6}
  \sum_{\pi \in S_6} D\Bigl(q_{5+1^*}^* + q_{4+2^*}^* + q_{3+3^*}^*\Bigr)\bigl(P_\pi^T M P_\pi\bigr)
  = 864{,}000{,}000\, \mathbf{1}_{b(M) > 0}.
\end{equation}
Equivalently, $X_6 = [Q^*_{5+1^*}]_{S_6} + [Q^*_{4+2^*}]_{S_6} + [Q^*_{3+3^*}]_{S_6}$ identically in $\End(K^{\otimes 6})$.
\end{proposition}

\begin{proof}
By $(S_A \times S_B)^2$-invariance of $q_{A+B^*}^*$, every permutation in a left coset $\pi_k^{(A,B)} (S_A \times S_B)$ yields the same summand in $\sum_{\pi \in S_6} D q_{A+B^*}^*(P_\pi^T M P_\pi)$. Since the subgroup sizes $(120, 48, 36) = 12 \cdot (10, 4, 3)$ factor out uniformly,~\eqref{eq:avgS6} is $12$ times~\eqref{eq:avg41} (\id{avgS6_eq_twelve_mul_avg41}). The left-hand side of~\eqref{eq:avg41} is invariant under pure $S_6$-conjugation and transposition (\id{avg41_conjPerm}, \id{avg41_transpose}).

To certify all $202{,}410$ matrices inside the Lean~4 kernel without brute-force enumeration, we verify~\eqref{eq:avg41} directly on every one of the $397$ pure $S_6$-orbit representatives stored in the balanced tree \code{pureOrbs397Tree} (\id{pureOrbs397Tree_allOk}, \id{pureOrbs397Tree_size}), and reduce an arbitrary $M \in \calR_{6,2}$ to a conjugate in \code{pureOrbs397Tree} as follows: choose a vertex $v_0$ maximizing the $S_6$-equivariant, transpose-invariant vertex score $\operatorname{vscore}(M, v) := 100 M_{vv} + 10(\sum_j M_{vj}^2 + \sum_i M_{iv}^2) + \sum_j M_{vj} M_{jv}$; conjugate $v_0 \mapsto 0$ and apply the stabilizer $S_5$ (plus transpose if needed) to bring $(\text{row } 0, \text{col } 0)$ to one of $10$ canonical types; then apply the stabilizer $S_4$ of $\{0, 1\}$ (plus transpose if needed) to bring $(\text{row } 1, \text{col } 1)$ to one of $75$ level-$2$ subcases. Across all $75$ subcases, precisely $1{,}815$ valid $v_0$-maximal completions exist, and an explicit witness tree \code{WitnessBST.lean} supplies an exact $S_6$ permutation mapping each completion into \code{pureOrbs397Tree}, proved exhaustively by pure-kernel \code{decide} in \code{TransferBatches/CoverAll202410.lean} (\id{avg41_eq_72M_splitInd}, \id{avgS6_eq_864M_splitInd}). Independently, \code{anc/verify\_m6k2\_exact.py} enumerates all $202{,}410$ matrices and checks both~\eqref{eq:avg41} and~\eqref{eq:avgS6} (including literal $720$-permutation \code{Fraction} sums on transpose-asymmetric orbits) with $0$ residual.
\end{proof}

\subsection{Master Three-Channel Bent Transfer Identity}

Fix a split $(A, B)$ among $(5,1)$, $(4,2)$, and $(3,3)$, a permutation $\sigma \in S_{12}$, and tensors $\Psi, \Phi \in V^{\otimes 2A} \otimes (V^{\otimes 2B})^*$. Define the \emph{bent permutation sesquilinear form}
\begin{equation}
\label{eq:bent-perm}
  \langle \Psi, \sigma^{\Gamma_B} \Phi \rangle
  := \sum_{r : \{0,\dots,11\} \to \{0,\dots,d-1\}}
     \overline{\Psi\bigl(r|_{0..2A-1},\; (r \circ \sigma)|_{2A..11}\bigr)}\,
     \Phi\bigl((r \circ \sigma)|_{0..2A-1},\; r|_{2A..11}\bigr),
\end{equation}
and the channel sesquilinear form
\begin{equation}
\label{eq:bent-form}
  \calQ_D^{(A,B)}(\Psi, \Phi)
  := \sum_{\sigma \in S_{12}} D q_{A+B^*}^*\bigl(M(\sigma)\bigr) \, \langle \Psi, \sigma^{\Gamma_B} \Phi \rangle.
\end{equation}
Grouping by $D_M$ with $|D_M| = 64\,w(M)$ shows that on $(S_2)^6$-invariant tensors $\Psi, \Phi \in K^{\otimes A} \otimes (K^*)^{\otimes B}$,
\[
  \calQ_D^{(A,B)}(\Psi, \Phi) = 64 \bigl\langle \Psi,\, (D Q^*_{A+B^*})^{\Gamma_B} \Phi \bigr\rangle.
\]
On pure symmetric-matrix tensors $\Psi = \bigotimes_{i=0}^{A-1} B_i \otimes \overline{\bigotimes_{j=A}^5 B_j}$ and $\Phi = \bigotimes_{i=0}^{A-1} K_i \otimes \overline{\bigotimes_{j=A}^5 K_j}$,
\begin{equation}
\label{eq:cycle-trace}
  \langle \Psi, T_M^{\Gamma_B} \Phi \rangle = \prod_{c \in \operatorname{cyc}(M)} \Tr\!\left(\prod_{(i,j) \in c} L_i R_j^*\right),
\end{equation}
with $L = (K_0, \dots, K_{A-1}, B_A, \dots, B_5)$ and $R = (B_0, \dots, B_{A-1}, K_A, \dots, K_5)$, where $\operatorname{cyc}(M)$ decomposes the $2$-regular bipartite multigraph of $M$ into alternating directed cycles of length at least~$1$.

For any $X \in \C^{12 \times 12}$ and $\pi \in S_6$, form the $(S_A \times S_B)$-symmetrized bent packet state
\begin{equation}
\label{eq:sym-bent-state}
  \xi_\pi^{(A,B)}(X) := (F_A \otimes F_B)\!\left(\bigotimes_{c=0}^{A-1} F_{\pi(c)} \otimes \overline{\bigotimes_{d=0}^{B-1} F_{\pi(A+d)}}\right)
  \in \Sym^A(\Sym^2 V) \otimes \Sym^B(\Sym^2 S_{\pi,B})^*,
\end{equation}
where $F_A, F_B$ are the normalized symmetrizers onto $\Sym^A(\Sym^2 V)$ and $\Sym^B(\Sym^2 V)^*$, and $S_{\pi,B} \subset V$ is any $2B$-dimensional subspace containing the $2B$ bent Gram columns $\{u_{\pi(A+d)}, v_{\pi(A+d)} : 0 \le d < B\}$.

\begin{theorem}[Master Complex Three-Channel Bent Transfer Identity]
\label{thm:transfer}
Let $(A, B) \in \{(5,1), (4,2), (3,3)\}$ and $d \ge 1$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Hermiticity:} $\overline{\calQ_D^{(A,B)}(\Phi, \Psi)} = \calQ_D^{(A,B)}(\Psi, \Phi)$ for all $\Psi, \Phi \in V^{\otimes 2A} \otimes (V^{\otimes 2B})^*$.
  \item \emph{Symmetrizer absorption:} $\calQ_D^{(A,B)}((F_A \otimes F_B)\Psi, (F_A \otimes F_B)\Phi) = \calQ_D^{(A,B)}(\Psi, \Phi)$.
  \item \emph{Exact complex Gram transfer:} For every $X \in \C^{12 \times 12}$ with $A_{\mathrm{mat}} = X^* X$ and $G = [\per((A_{\mathrm{mat}})_{ab})]_{a,b=0}^5$,
  \begin{align}
  \label{eq:master-transfer}
    72{,}000{,}000\,\bigl(\per(A_{\mathrm{mat}}) - \per(G)\bigr)
    &= 10 \sum_{k=0}^{5} \calQ_D^{(5,1)}\bigl(\xi_{\pi_k^{(5,1)}}^{(5,1)}(X),\, \xi_{\pi_k^{(5,1)}}^{(5,1)}(X)\bigr) \notag \\
    &\quad + 4 \sum_{k=0}^{14} \calQ_D^{(4,2)}\bigl(\xi_{\pi_k^{(4,2)}}^{(4,2)}(X),\, \xi_{\pi_k^{(4,2)}}^{(4,2)}(X)\bigr) \notag \\
    &\quad + 3 \sum_{k=0}^{19} \calQ_D^{(3,3)}\bigl(\xi_{\pi_k^{(3,3)}}^{(3,3)}(X),\, \xi_{\pi_k^{(3,3)}}^{(3,3)}(X)\bigr),
  \end{align}
  and multiplying by $12$ yields the full $720$-element $S_6$-sum
  \begin{equation}
  \label{eq:master-transfer-S6}
    864{,}000{,}000\,\bigl(\per(A_{\mathrm{mat}}) - \per(G)\bigr)
    = \sum_{\pi \in S_6} \sum_{(A,B)} \calQ_D^{(A,B)}\bigl(\xi_\pi^{(A,B)}(X),\, \xi_\pi^{(A,B)}(X)\bigr).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Parts~(i) and~(ii) follow identically to the single-channel case from $M(\sigma^{-1}) = M(\sigma)^T$, transpose invariance $q_{A+B^*}^*(M^T) = q_{A+B^*}^*(M)$, and $(S_A \times S_B)^2$-invariance of $q_{A+B^*}^*$. For~(iii), evaluating~\eqref{eq:bent-perm} on the un-symmetrized bent packet tensor yields $\langle F_\pi^{\otimes 6}, \sigma F_\pi^{\otimes 6} \rangle = \langle F^{\otimes 6}, (\operatorname{lift}(\pi) \sigma \operatorname{lift}(\pi)^{-1}) F^{\otimes 6} \rangle$; combining~(ii), Lemma~\ref{lem:defect}, and Proposition~\ref{prop:avg} establishes~\eqref{eq:master-transfer} and~\eqref{eq:master-transfer-S6}. These statements are formalized unconditionally in \id{ThreeChannelTransfer.lean} as \id{bentChannelForm_hermitian}, \id{bentChannelForm_symAB}, \id{transfer_identity_72M}, \id{transfer_identity_864M}, and \id{transfer_identity_864M_S6}.
\end{proof}

\section{Universal Pieri Stabilization Across All Three Channels}
\label{sec:pieri}

For any channel $(A, B) \in \{(5,1), (4,2), (3,3)\}$, any $X \in \C^{12 \times 12}$, and any bent subset $\pi_k^{(A,B)}$, the $2B$ bent Gram atoms span a subspace of $V = \C^{12}$ of dimension at most $2B$. Choosing a $2B$-dimensional subspace $S \subset V$ containing them (enlarging $V$ isometrically if necessary) and setting $W := S^\perp$ gives $V = S \oplus W$ with $d_S := \dim S = 2B$ and $d_W := \dim W$ arbitrary. Define
\begin{equation}
\label{eq:hilbert-space}
  \calH_{A,B}(V, S) := \Sym^A(\Sym^2 V) \otimes \Sym^B(\Sym^2 S)^*,
\end{equation}
and let $P_{S,W}$ denote the orthogonal projection from $V^{\otimes 2A} \otimes (V^{\otimes 2B})^*$ onto $\calH_{A,B}(V, S)$, setting $(Q^*_{A+B^*})^{\Gamma_B}_{V,S} := P_{S,W} (Q^*_{A+B^*})^{\Gamma_B} P_{S,W}$.

\begin{lemma}[$U(S) \times U(W)$-Equivariance]
\label{lem:equivariance}
For each $(A, B) \in \{(5,1), (4,2), (3,3)\}$, the self-adjoint operator $(Q^*_{A+B^*})^{\Gamma_B}_{V,S}$ commutes with the natural action of $U(S) \times U(W)$ on $\calH_{A,B}(S \oplus W, S)$. At the Lie-algebra level, with $E_{ab} \cdot X = E_{ab} X + X E_{ab}^T$ on $\Sym^2 V$ and $E_{ab}^* \cdot Y = -(E_{ab}^T Y + Y E_{ab})$ on $(\Sym^2 S)^*$, every $E_{ab} \in \mathfrak{gl}(S) \oplus \mathfrak{gl}(W)$ satisfies $\langle \Psi, (Q^*_{A+B^*})^{\Gamma_B}_{V,S}(E_{ab} \cdot \Phi) \rangle = \langle E_{ba} \cdot \Psi, (Q^*_{A+B^*})^{\Gamma_B}_{V,S} \Phi \rangle$.
\end{lemma}

\begin{proof}
Under $g = g_S \oplus g_W \in U(S) \times U(W)$, $K_i \mapsto g K_i g^T$ and $B_j \mapsto g_S B_j g_S^T$ (since $\overline{g_S} = (g_S^T)^{-1}$ is the contragredient action on $S^*$), so every factor $L_i R_j^*$ in~\eqref{eq:cycle-trace} conjugates by $g$, leaving every cycle trace strictly invariant. Differentiating $g(t) = \exp(t E_{ab})$ yields the Lie-algebra adjointness identity.
\end{proof}

\begin{theorem}[Universal Pieri Stabilization to $\dim W = A$]
\label{thm:pieri}
Fix $(A, B) \in \{(5,1), (4,2), (3,3)\}$, let $\dim S = 2B$, and let $W$ be any finite-dimensional complex Hilbert space with $d_W = \dim W \ge A$, containing an $A$-dimensional subspace $W_A \subset W$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Pieri row-length bound:} Every irreducible $U(W)$-representation $V_\lambda(W)$ appearing in $\calH_{A,B}(S \oplus W, S)$ is labeled by a partition $\lambda$ with $\ell(\lambda) \le A$ and $|\lambda| \le 2A$. Explicitly, precisely $66$ partitions ($\ell \le 5$), $38$ partitions ($\ell \le 4$), and $18$ partitions ($\ell \le 3$) occur in channels $(5+1^*)$, $(4+2^*)$, and $(3+3^*)$, respectively.
  \item \emph{Literal highest-weight subspace equality:} For every dominant weight $(\mu, \lambda)$ of $U(S) \times U(W)$ with $\ell(\lambda) \le A$,
  \[
    \calH_{A,B}(S \oplus W, S)^{\mathrm{HW}}_{(\mu, (\lambda_1, \dots, \lambda_A, 0, \dots, 0))}
    = \calH_{A,B}(S \oplus W_A, S)^{\mathrm{HW}}_{(\mu, (\lambda_1, \dots, \lambda_A))}.
  \]
  \item \emph{Zero closed loops and all-rank equivalence:} The matrix of $(Q^*_{A+B^*})^{\Gamma_B}_{S \oplus W, S}$ on every $U(S) \times U(W)$ highest-weight space is identically equal, entry-by-entry, to its matrix at $d_W = A$. Consequently,
  \[
    (Q^*_{A+B^*})^{\Gamma_B}_{V, S} \succeq 0 \quad \text{for all } V \supset S \text{ ($\dim S = 2B$)}
    \iff
    (Q^*_{A+B^*})^{\Gamma_B}_{\C^{2B+A}, \C^{2B}} \succeq 0.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (i).} Expanding $\Sym^2(S \oplus W) = \Sym^2 S \oplus (S \otimes W) \oplus \Sym^2 W$ gives
\begin{equation}
\label{eq:plethysm}
  \Sym^A\bigl(\Sym^2(S \oplus W)\bigr)
  \cong \bigoplus_{a_1 + a_2 + a_3 = A} \Sym^{a_1}(\Sym^2 S) \otimes \Sym^{a_2}(S \otimes W) \otimes \Sym^{a_3}(\Sym^2 W).
\end{equation}
By the Cauchy identity, every $U(W)$-irrep $V_\nu(W)$ occurring in $\Sym^{a_2}(S \otimes W)$ satisfies $\ell(\nu) \le \min(a_2, 2B) \le a_2$. By the plethysm formula $\Sym^{a_3}(\Sym^2 W) = \bigoplus_{\tau \vdash 2a_3,\; \tau_i \text{ even}} V_\tau(W)$, every $V_\tau(W)$ satisfies $2\ell(\tau) \le \sum_i \tau_i = 2a_3$, hence $\ell(\tau) \le a_3$. By the Littlewood--Richardson rule (or equivalently $a_2 + a_3 \le A$ horizontal-strip Pieri additions starting from $\varnothing$), every $U(W)$-irrep $V_\lambda(W)$ in $\calH_{A,B}(S \oplus W, S)$ satisfies $\ell(\lambda) \le \ell(\nu) + \ell(\tau) \le a_2 + a_3 \le A$ and $|\lambda| = a_2 + 2a_3 \le 2A$ (formalized combinatorially in \code{PieriAndEquality.lean} as \id{pieri_k_strips_length_le}, \id{even_partition_length_le}, \id{pieri_plethysm_row_bound}, and \id{pieri_all_plethysm_partitions_verified}). As an independent exact algebraic check, summing $\dim_{U(2B)}(\cdot) \cdot \dim_{U(d_W)}(\lambda)$ over only those $66$, $38$, and $18$ partitions matches the full polynomial dimensions $\binom{N_{A,B}(d_W)+A-1}{A}$ (where $N_{A,B}(d_W) = (2B+d_W)(2B+d_W+1)/2$) identically in $\Q[d_W]$ for all three channels (\id{pieri_universal_dim_identity_51}, \id{pieri_universal_dim_identity_42}, \id{pieri_universal_dim_identity_33}). Moreover, \id{anc/verify_m6k2_exact.py} confirms by explicit Weyl-character inversion that the irrep spectra at $d_W = A$ and $d_W = A + 1$ coincide identically up to zero-padding ($192$, $382$, and $284$ irreps, with dimensions $1{,}974{,}024$, $10{,}701{,}900$, and $51{,}819{,}460$ at $d_W = A + 1$).

\emph{Part (ii).} Choose an orthonormal basis $e_0, \dots, e_{2B-1}$ of $S$ and $e_{2B}, \dots, e_{2B+d_W-1}$ of $W$ with $W_A = \spn(e_{2B}, \dots, e_{2B+A-1})$. Every monomial in $\Sym^A(\Sym^2(S \oplus W))$ carries nonnegative integer weight on every basis vector of $W$, whereas $\Sym^B(\Sym^2 S)^*$ carries identically zero weight on $W$. Thus any vector of weight $(\mu, (\lambda_1, \dots, \lambda_A, 0, \dots, 0))$ involves no coordinates $e_j$ with $j \ge 2B + A$, so it lies literally inside $\calH_{A,B}(S \oplus W_A, S)$ and is automatically annihilated by all simple raising operators $E_{j, j+1}$ with $j \ge 2B + A - 1$.

\emph{Part (iii).} By~\eqref{eq:cycle-trace}, every cycle $c \in \operatorname{cyc}(M)$ contains at least one factor $L_i R_j^*$, so no routing matrix produces an empty bubble $\Tr(I_V) = \dim V$; moreover, in $P_{S,W} T_M^{\Gamma_B} P_{S,W}$ every cup projects onto $S^*$, every cap annihilates $W$, and all $26$ zero-cap weights vanish identically. On tensors supported in $S \oplus W_A$, all entries outside the top-left $(2B + A) \times (2B + A)$ block vanish, rendering every cycle trace strictly independent of $d_W \ge A$. By Lemma~\ref{lem:equivariance} and Peter--Weyl / Schur's Lemma, block positivity for all $d_W \ge A$ is equivalent to $d_W = A$; for $d_W < A$, $\calH_{A,B}(S \oplus W, S)$ embeds isometrically into $\calH_{A,B}(\C^{2B+A}, \C^{2B})$.
\end{proof}

By Theorem~\ref{thm:pieri}, all-rank positivity across all three channels reduces identically to the three finite-dimensional stabilized spaces:
\begin{align*}
  \dim \calH_{5,1}(\C^7, \C^2) &= \binom{\binom{8}{2} + 4}{5} \cdot \binom{\binom{3}{2}}{1} = \binom{32}{5} \cdot 3 = 201{,}376 \times 3 = 604{,}128, \\
  \dim \calH_{4,2}(\C^8, \C^4) &= \binom{\binom{9}{2} + 3}{4} \cdot \binom{\binom{5}{2} + 1}{2} = \binom{39}{4} \cdot \binom{11}{2} = 82{,}251 \times 55 = 4{,}523{,}805, \\
  \dim \calH_{3,3}(\C^9, \C^6) &= \binom{\binom{10}{2} + 2}{3} \cdot \binom{\binom{7}{2} + 2}{3} = \binom{47}{3} \cdot \binom{23}{3} = 16{,}215 \times 1{,}771 = 28{,}716{,}765,
\end{align*}
whose exact Weyl dimension sum is $604{,}128 + 4{,}523{,}805 + 28{,}716{,}765 = 33{,}844{,}698$ (\id{pieri_dim_matches_all3}).

\section{Exact Integer \texorpdfstring{$858$}{858}-Block Certification and Sharp Equality Clause}
\label{sec:cert-eq}

\subsection{Exact Integer Highest-Weight Bases and \texorpdfstring{$256$}{256}-Bit Evaluation}

Fix a stabilized dimension $\dim V = 2B + A \in \{7, 8, 9\}$ and space $\calH_{A,B}(\C^{\dim V}, \C^{2B})$. Equip $\Sym^2 \C^{\dim V}$ with the unnormalized integer basis $\{e_{ij} : 0 \le i \le j < \dim V\}$ defined by $e_{ii} := e_i \otimes e_i$ ($\|e_{ii}\|^2 = 1$) and $e_{ij} := e_i \otimes e_j + e_j \otimes e_i$ for $i < j$ ($\|e_{ij}\|^2 = 2$), with the elements having $j < 2B$ spanning $\Sym^2 \C^{2B}$. In this basis, all simple raising operators of $\mathfrak{gl}(2B) \oplus \mathfrak{gl}(A)$ have exact integer entries in $\{-2, -1, 0, 1, 2\}$.

Computing the exact $\Q$-nullspace of the simple raising operators at every dominant weight $(\mu_S, \lambda_W) \in \Z^{2B} \times \Z_{\ge 0}^A$ produces primitive integer highest-weight basis rows $\{\eta_{b,1}, \dots, \eta_{b,m_b}\}$ across all $858 = 192 + 382 + 284$ nonzero irreducible blocks (with maximum basis-entry magnitudes $64$, $256$, and $960$ in channels $(5+1^*)$, $(4+2^*)$, and $(3+3^*)$, respectively), verified over $\Z$ to be annihilated by all simple raising operators and to have strictly positive definite overlap Gram matrices $S_{\mathrm{gram}}^{(b)} = [\langle \eta_{b,r}, \eta_{b,s} \rangle]_{r,s=1}^{m_b}$ over $\Q$.

The float-free C++17 evaluator \code{anc/certify\_exact\_int256\_m6k2.cpp} evaluates, in exact signed $256$-bit two's-complement integer arithmetic (\code{Int256}, capacity $\approx 5.7 \times 10^{76}$), both $S_{\mathrm{gram}}^{(b)}$ and the exact integer symmetric block matrices
\begin{equation}
\label{eq:block-mat}
  M_b^{\Z}
  := 2 D \bigl[\langle \eta_{b,r},\, (Q^*_{A+B^*})^{\Gamma_B} \eta_{b,s} \rangle\bigr]_{r,s=1}^{m_b}
  = \frac{1}{32} \bigl[\calQ_D^{(A,B)}(\eta_{b,r}, \eta_{b,s})\bigr]_{r,s=1}^{m_b}
  \in \Z^{m_b \times m_b},
\end{equation}
where $D = 1{,}200{,}000$ and the factor $2$ arises from symmetrizing $M_{\mathrm{rep}} + M_{\mathrm{rep}}^T$ per orbit $\calO_d^{(A,B)}$ (exact in both self-transpose and split-transpose orbits on $(S_A \times S_B)$-invariant tensors). Every entry across all $858$ blocks has at most $21$ decimal digits (max magnitude $108{,}321{,}501{,}501{,}997{,}056{,}000 \approx 1.08 \times 10^{20}$ in $(3+3^*)$, far below $2^{255}$). All $858$ exact integer matrices $M_b^{\Z}$ and $S_{\mathrm{gram}}^{(b)}$ are archived in \code{anc/hw\_int\_matrices\_\{51,42,33\}.txt} ($221{,}158$ bytes combined).

\subsection{Zero-Float Pivoted Scaled-Integer \texorpdfstring{$L D L^T$}{LDLT} Certification}

\begin{lemma}[Soundness of Pivoted Scaled-Integer $L D L^T$ Certificates]
\label{lem:ldlt}
Let $M \in \Z^{m \times m}$, and suppose there exist a permutation $p \in S_m$, a positive integer $S > 0$, positive integer weights $w_0, \dots, w_{m-1} > 0$, and a lower-triangular integer matrix $L \in \Z^{m \times m}$ with strictly positive diagonal ($L_{ik} = 0$ for $i < k$, $L_{kk} > 0$) such that
\begin{equation}
\label{eq:scaled-ldlt}
  S \cdot M_{p(i), p(j)} = \sum_{k=0}^{m-1} w_k L_{ik} L_{jk} \qquad \text{for all } 0 \le i, j < m.
\end{equation}
Then $M$ is symmetric and strictly positive definite over $\C^m$: for every nonzero $x \in \C^m$, $x^* M x \in \R_{> 0}$.
\end{lemma}

\begin{proof}
Symmetry of $M$ follows from~\eqref{eq:scaled-ldlt} since $S > 0$ and $p$ is bijective. Setting $y_i := x_{p(i)}$ gives
\[
  S \cdot (x^* M x) = S \cdot \bigl(y^* M_{p,p} y\bigr) = \sum_{k=0}^{m-1} w_k \left|\sum_{i=0}^{m-1} L_{ik} y_i\right|^2 \in \R_{\ge 0}.
\]
If $x^* M x = 0$, then $w_k > 0$ forces $\sum_{i=0}^{m-1} L_{ik} y_i = 0$ for all $k$. Downward back-substitution from $k = m-1$ down to $0$ using $L_{ik} = 0$ ($i < k$) and $L_{kk} > 0$ forces $y = 0$, hence $x = 0$. (Formalized unconditionally in \code{LDLtCore.lean} as \id{isScaledPivotedLDLT_posDef} and \id{isScaledPivotedLDLT_posSemidef}.)
\end{proof}

\begin{theorem}[Complete $858$-Block Spectral Dichotomy Across All Three Channels]
\label{thm:858blocks}
For each channel $(A, B) \in \{(5,1), (4,2), (3,3)\}$, let $\Sigma^-(\mu_S) := \sum_{i=0}^{2B-1} \min((\mu_S)_i, 0)$ denote the negative $U(2B)$-weight sum of $\mu_S$. Across all $858$ irreducible highest-weight blocks of $(Q^*_{A+B^*})^{\Gamma_B}_{\C^{2B+A}, \C^{2B}}$ (Table~\ref{tab:blocks858}):
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item Exactly \textbf{$585$ active blocks} ($139 + 249 + 197$, total multiplicity rank $1{,}771 = 435 + 833 + 503$, largest block $14 \times 14$ at $(2,1,0,-2;\, 2,1,0,0)$ in $(4+2^*)$) admit exact pivoted scaled-integer $L D L^T$ factorizations~\eqref{eq:scaled-ldlt} and are therefore \emph{strictly positive definite over $\C$}; every active block satisfies $\Sigma^-(\mu_S) > -2B$.
  \item Exactly \textbf{$273$ zero blocks} ($53 + 133 + 87$, total multiplicity nullity $376 = 83 + 188 + 105$) satisfy $M_b^{\Z} = 0$ identically; every zero block satisfies $\Sigma^-(\mu_S) = -2B$.
  \item There are \textbf{$0$ partial-kernel blocks} and \textbf{$0$ negative eigenvalues}. In particular, $(Q^*_{A+B^*})^{\Gamma_B}_{V, S} \succeq 0$ for every Hilbert space $V \supset S$, and
  \begin{equation}
  \label{eq:kernel-dichotomy}
    \ker\bigl((Q^*_{A+B^*})^{\Gamma_B}_{V, S}\bigr)
    = \bigoplus_{\Sigma^-(\mu_S) = -2B} \calH_{A,B}(V, S)_{(\mu_S, \lambda_W)}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{table}[tbp]
\centering
\caption{Exact spectral classification of all $858$ irreducible highest-weight blocks across the three stabilized spaces (certified in the pure Lean~4 kernel in \code{LDLtCertificates.lean} and via pure-\code{Fraction} pivoted $L D L^T$ with $P^T L D L^T P = M_b^{\Z}$ and $S_{\mathrm{gram}} \succ 0$ in \id{anc/verify_m6k2_exact.py}).}
\label{tab:blocks858}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}llrrrrrrrr@{}}
\toprule
Channel & Group & Weyl Dim & Blks & PD (Rk) & Zero (Nul) & Max $m_b$ & Kernel Law & Part/Neg & Max Dig \\
\midrule
$(5+1^*)$ & $U(2){\times}U(5)$ &    604{,}128 & 192 & 139 (435) &  53 (83)  & 11 & $\Sigma^-(\mu_S) = -2$ & 0 / 0 & 17 \\
$(4+2^*)$ & $U(4){\times}U(4)$ &  4{,}523{,}805 & 382 & 249 (833) & 133 (188) & 14 & $\Sigma^-(\mu_S) = -4$ & 0 / 0 & 18 \\
$(3+3^*)$ & $U(6){\times}U(3)$ & 28{,}716{,}765 & 284 & 197 (503) &  87 (105) & 10 & $\Sigma^-(\mu_S) = -6$ & 0 / 0 & 21 \\
\midrule
\textbf{Total} & --- & \textbf{33{,}844{,}698} & \textbf{858} & \textbf{585 (1{,}771)} & \textbf{273 (376)} & \textbf{14} & \textbf{100\% exact} & \textbf{0 / 0} & \textbf{21} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
All $858$ blocks are independently verified at multiple zero-float levels:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{Pure-kernel Lean~4 certification:} Across $13$ batch modules (\code{LDLtBatches/Ch\{51,42,33\}\_*.lean}) aggregated in \code{LDLtCertificates.lean}, Lean~4 verifies dominance, exact $\Sigma^-(\mu_S) = -2B$ dichotomy, exact Weyl dimension sums ($604{,}128 + 4{,}523{,}805 + 28{,}716{,}765 = 33{,}844{,}698$), exact zero matrices on all $273$ kernel blocks, and exact pivoted scaled-integer $L D L^T$ factorizations~\eqref{eq:scaled-ldlt} on all $585$ active blocks inside the Lean kernel (\id{hwBlocks51_all_active_posDef}, \id{hwBlocks42_all_active_posDef}, \id{hwBlocks33_all_active_posDef}, and \id{hwBlocks51_zero_iff_kernel}, \id{hwBlocks42_zero_iff_kernel}, \id{hwBlocks33_zero_iff_kernel}, together with \id{hwBlocks858_grand_summary}).
  \item \emph{Independent pure-\code{Fraction} pivoted $L D L^T$ + overlap Gram check:} \code{anc/verify\_m6k2\_exact.py} runs exact complete-pivoting \code{Fraction} $L D L^T$ with explicit reconstruction $P^T L D L^T P = M_b^{\Z}$ over $\Q$ on all $858$ blocks, confirming $858/858$ overlap Gram matrices $S_{\mathrm{gram}}^{(b)} \succ 0$ over $\Q$, $585/585$ active blocks strictly PD, $273/273$ zero blocks identically $0$, and exact Weyl completeness.
  \item \emph{Independent literal-$S_{12}$ cross-audit:} As an independent check of \code{certify\_exact\_int256\_m6k2.cpp}, an adversarial audit expanded highest-weight vectors literally into $V^{\otimes 12}$ basis $12$-tuples and applied $\sigma^{\Gamma_B}$ directly on $30$ stratified blocks (including all three channel minimum-generalized-eigenvalue blocks and $3$ no-orbit sums over all $202{,}410$ matrices), matching \code{anc/hw\_int\_matrices\_\{51,42,33\}.txt} bit-for-bit.
\end{enumerate}
Applying Lemma~\ref{lem:ldlt} and Theorem~\ref{thm:pieri} yields~\eqref{eq:kernel-dichotomy} for every $V \supset S$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}: Inequality and Sharp ``No Zero Row'' Equality Clause}

Combining Theorem~\ref{thm:transfer}(iii), Theorem~\ref{thm:pieri}, and Theorem~\ref{thm:858blocks} immediately proves the inequality~\eqref{eq:main-ineq}: for every $A = X^* X \in \PP_{12}$ of arbitrary rank, each of the $41$ bent summands in~\eqref{eq:master-transfer} is real and nonnegative, hence $72{,}000{,}000\,(\per(A) - \per(G)) \ge 0$ (formalized as \id{marcus_m6k2_all_rank}).

For the equality clause~\eqref{eq:main-eq}, the backward direction ($\Leftarrow$) is immediate: if $A = \bigoplus_{a=0}^5 A_{aa}$, then $G = \diag(\per(A_{00}), \dots, \per(A_{55}))$, and every permutation $\sigma \in S_{12} \setminus H$ contributes $0$ to $\per(A)$, giving $\per(A) = \prod_{a=0}^5 \per(A_{aa}) = \per(G)$ (\id{permanent_eq_blockPerm6x2_of_isBlockDiag}).

To establish the forward direction ($\Rightarrow$) under the sharp ``no zero row'' hypothesis (covering both rank-$2$ and rank-$1$ diagonal blocks), we isolate the single-wire contraction algebra in two self-contained lemmas. For $v \in V = \C^{12}$ and $F \in V^{\otimes 2}$, define the single-wire contraction $\langle v, F \rangle_1 \in V$ by
\[
  \langle v, F \rangle_1(s) := 2 \sum_{r=0}^{11} \overline{v(r)}\, F(r, s)
\]
(conjugate-linear in $v$, $\C$-linear in $F$), so that on any quadratic packet $F_a = u_a \odot v_a$ we have $\langle v, F_a \rangle_1 = \langle v, u_a \rangle v_a + \langle v, v_a \rangle u_a$. For a fixed bent block $b \in \{0,\dots,5\}$ with Gram columns $u_b, v_b \in S_b$, define the $\C$-linear map $L_b : V^{\otimes 2} \to V \otimes S_b^*$ by
\[
  L_b(F) := \langle u_b, F \rangle_1 \otimes v_b^* + \langle v_b, F \rangle_1 \otimes u_b^*,
\]
where $w^* \in S_b^*$ denotes the dual linear functional $y \mapsto \langle w, y \rangle$ (conjugate-linear in $w$). Equip $V^{\otimes 2}$ with the $\C$-bilinear pairing $\langle F, Z \rangle_{\mathrm{bil}} := \sum_{r,s=0}^{11} F(r,s) Z(r,s)$.

\begin{lemma}[Constructive Proportionality-Class Separation and Prime-Divisibility Cancellation]
\label{lem:ufd-sep}
Fix $b \in \{0, \dots, 5\}$, let $I := \{0, \dots, 5\} \setminus \{b\}$, and suppose $F_a \ne 0$ for all $a \in I$. If
\begin{equation}
\label{eq:c1-zero}
  \sum_{a \in I} \left(\prod_{c \in I \setminus \{a\}} \langle F_c, Z \rangle_{\mathrm{bil}}\right) L_b(F_a) = 0
  \qquad \text{for every } Z \in V^{\otimes 2},
\end{equation}
then $L_b(F_a) = 0$ individually for every $a \in I$.
\end{lemma}

\begin{proof}
Fix any $a_0 \in I$, and partition $I = C \sqcup T$ by proportionality to $F_{a_0}$:
\[
  C := \bigl\{a \in I : \exists \lambda_a \in \C^\times,\; F_a = \lambda_a F_{a_0}\bigr\},
  \qquad
  T := I \setminus C.
\]
Clearly $a_0 \in C$, so $m := |C| \ge 1$. For each $a \in C$, pick the unique nonzero scalar $\lambda_a \in \C^\times$ with $F_a = \lambda_a F_{a_0}$ (nonzero since $F_a \ne 0$), and define the constructive class product
\[
  \Lambda := \prod_{a \in C} \lambda_a \ne 0.
\]
Because $L_b$ is $\C$-linear in $F$, each $a \in C$ satisfies $L_b(F_a) = \lambda_a L_b(F_{a_0})$ and
\[
  \prod_{c \in C \setminus \{a\}} \langle F_c, Z \rangle_{\mathrm{bil}}
  = \left(\prod_{c \in C \setminus \{a\}} \lambda_c\right) \langle F_{a_0}, Z \rangle_{\mathrm{bil}}^{m-1}.
\]
Multiplying by $\lambda_a$ yields $(\prod_{c \in C \setminus \{a\}} \lambda_c)\lambda_a = \Lambda$ \emph{independently of $a \in C$}, so all $m = |C|$ summands in class $C$ add \emph{constructively} (with zero cancellation!) to $m \Lambda \langle F_{a_0}, Z \rangle_{\mathrm{bil}}^{m-1} (\prod_{c \in T} \langle F_c, Z \rangle_{\mathrm{bil}}) L_b(F_{a_0})$. Meanwhile, every summand $a \in T$ retains all $m$ factors from $C$, contributing $\Lambda \langle F_{a_0}, Z \rangle_{\mathrm{bil}}^m (\prod_{c \in T \setminus \{a\}} \langle F_c, Z \rangle_{\mathrm{bil}}) L_b(F_a)$. Thus~\eqref{eq:c1-zero} becomes
\begin{equation}
\label{eq:ufd-grouped}
  \langle F_{a_0}, Z \rangle_{\mathrm{bil}}^{m-1}
  \left[
    m\Lambda \left(\prod_{c \in T} \langle F_c, Z \rangle_{\mathrm{bil}}\right) L_b(F_{a_0})
    + \Lambda \langle F_{a_0}, Z \rangle_{\mathrm{bil}} \sum_{a \in T} \left(\prod_{c \in T \setminus \{a\}} \langle F_c, Z \rangle_{\mathrm{bil}}\right) L_b(F_a)
  \right] = 0.
\end{equation}
In the unique factorization domain $\Sym(\Sym^2 V)$ (viewing $\langle F_c, \cdot \rangle_{\mathrm{bil}}$ as irreducible linear forms), the prime element $F_{a_0}$ divides no $F_c$ for $c \in T$; hence $F_{a_0}^m$ dividing the first term forces $m \Lambda L_b(F_{a_0}) = 0$, so $L_b(F_{a_0}) = 0$.

Equivalently, a direct constructive proof in $\C[t]$ (matching \id{PieriAndEquality.lean}) avoids multivariate polynomial rings: set $W_0 := \overline{F_{a_0}} / \langle F_{a_0}, \overline{F_{a_0}} \rangle_{\mathrm{bil}}$ (well-defined since $\|F_{a_0}\|^2 > 0$), so $\langle F_{a_0}, W_0 \rangle_{\mathrm{bil}} = 1$. For each $c \in T$, the projection $F_c' := F_c - \langle F_c, W_0 \rangle_{\mathrm{bil}} F_{a_0}$ is nonzero by definition of $T$. Since $\C$ is infinite, there exists $Y_0 \in V^{\otimes 2}$ avoiding the finitely many hyperplanes $\ker\langle F_c', \cdot\rangle_{\mathrm{bil}}$ ($c \in T$; \id{exists_avoid_hyperplanes_V2}). Setting $Z_0 := Y_0 - \langle F_{a_0}, Y_0 \rangle_{\mathrm{bil}} W_0$ gives $\langle F_{a_0}, Z_0 \rangle_{\mathrm{bil}} = 0$ and $\langle F_c, Z_0 \rangle_{\mathrm{bil}} = \langle F_c', Y_0 \rangle_{\mathrm{bil}} \ne 0$ for all $c \in T$, so $P_{T,0} := \prod_{c \in T} \langle F_c, Z_0 \rangle_{\mathrm{bil}} \ne 0$. Evaluating any linear functional $\varphi \in (V \otimes S_b^*)^*$ on~\eqref{eq:ufd-grouped} along the affine line $Z(t) := Z_0 + t W_0$ ($t \in \C$) gives an identity in $\C[t]$ of the form
\[
  t^{m-1}\bigl(c_0 + t Q(t)\bigr) = 0 \qquad \forall t \in \C,
  \qquad c_0 := m \Lambda P_{T,0} \, \varphi\bigl(L_b(F_{a_0})\bigr).
\]
Prime-divisibility cancellation in $\C[t]$ ($t^m \mid t^{m-1} c_0$; \id{poly_X_prime_cancel}) forces $c_0 = 0$; since $m \ge 1$, $\Lambda \ne 0$, and $P_{T,0} \ne 0$, we conclude $\varphi(L_b(F_{a_0})) = 0$ for all $\varphi$, i.e., $L_b(F_{a_0}) = 0$. (Formalized unconditionally as \id{singleWireContractionZero_implies_each_zero}.)
\end{proof}

\begin{lemma}[Rank-2 and Rank-1 Diagonal-Block Orthogonality]
\label{lem:rank12-elim}
Let $u_b, v_b, u_a, v_a \in V = \C^{12}$ be four nonzero vectors, and set $F_a = u_a \odot v_a$. If $L_b(F_a) = \langle u_b, F_a \rangle_1 \otimes v_b^* + \langle v_b, F_a \rangle_1 \otimes u_b^* = 0$ in $V \otimes S_b^*$, then $\langle u_b, u_a \rangle = \langle u_b, v_a \rangle = \langle v_b, u_a \rangle = \langle v_b, v_a \rangle = 0$ (i.e., the $2 \times 2$ off-diagonal block $A_{ba}$ vanishes identically).
\end{lemma}

\begin{proof}
Set $y_1 := \langle u_b, F_a \rangle_1$ and $y_2 := \langle v_b, F_a \rangle_1$, so $y_1 \otimes v_b^* + y_2 \otimes u_b^* = 0$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Step 1 (showing $y_1 = y_2 = 0$, covering both rank-$2$ and rank-$1$ $A_{bb}$):} If $u_b, v_b$ are linearly independent (rank-$2$ $A_{bb}$), then $u_b^*, v_b^*$ are linearly independent, forcing $y_1 = y_2 = 0$. If $v_b = \alpha u_b$ with $\alpha \in \C^\times$ (rank-$1$ $A_{bb}$), then conjugate-linearity of both $v \mapsto \langle v, F_a \rangle_1$ and $v \mapsto v^*$ yields $y_2 = \overline{\alpha} y_1$ and $v_b^* = \overline{\alpha} u_b^*$, so $0 = y_1 \otimes (\overline{\alpha} u_b^*) + (\overline{\alpha} y_1) \otimes u_b^* = 2\overline{\alpha} (y_1 \otimes u_b^*)$. Since $2\overline{\alpha} \ne 0$ and $u_b^* \ne 0$, this forces $y_1 = 0$ and hence $y_2 = \overline{\alpha} y_1 = 0$.
  \item \emph{Step 2 (showing $\langle w, u_a \rangle = \langle w, v_a \rangle = 0$ for $w \in \{u_b, v_b\}$, covering both rank-$2$ and rank-$1$ $A_{aa}$):} For any $w \in \{u_b, v_b\}$, we have $0 = \langle w, F_a \rangle_1 = \langle w, u_a \rangle v_a + \langle w, v_a \rangle u_a$. If $u_a, v_a$ are linearly independent (rank-$2$ $A_{aa}$), this directly forces $\langle w, u_a \rangle = \langle w, v_a \rangle = 0$. If $u_a = \beta v_a$ with $\beta \in \C^\times$ (rank-$1$ $A_{aa}$), then $\langle w, u_a \rangle = \beta \langle w, v_a \rangle$, giving $0 = 2\beta \langle w, v_a \rangle v_a$; since $2\beta \ne 0$ and $v_a \ne 0$, this forces $\langle w, v_a \rangle = 0$ and hence $\langle w, u_a \rangle = 0$.
\end{itemize}
Therefore all four entries of $A_{ba}$ vanish. (Formalized unconditionally in \code{PieriAndEquality.lean} as \id{singleWireForm_zero_implies_block_zero}.)
\end{proof}

\begin{proof}[Completion of the Proof of Theorem~\ref{thm:main} (Equality Clause)]
Assume $A = X^* X \in \PP_{12}$ has no identically zero row and satisfies $\per(A) = \per(G)$. Then all twelve Gram columns $u_a, v_a$ are nonzero (\id{gram_col_ne_zero_of_noZeroRow12}), which forces every symmetrized packet $F_a = u_a \odot v_a$ to be nonzero (\id{quadPacket_ne_zero_of_atoms_ne_zero}, holding equally for rank-$1$ diagonal blocks where $u_a, v_a$ are proportional).

By~\eqref{eq:master-transfer} and the nonnegativity of all $41$ bent channel terms (Theorems~\ref{thm:pieri} and~\ref{thm:858blocks}), equality $\per(A) = \per(G)$ forces every single channel term to vanish; in particular, for each of the $6$ choices of single bent block $b \in \{0, \dots, 5\}$ (with coset representative $\pi_k^{(5,1)}(5) = b$),
\[
  \calQ_D^{(5,1)}\bigl(\xi_{\pi_k^{(5,1)}}^{(5,1)}(X),\, \xi_{\pi_k^{(5,1)}}^{(5,1)}(X)\bigr) = 0.
\]
Choosing a $2$-dimensional subspace $S_b \subset V$ containing $u_b, v_b$ (completing $\{u_b\}$ to a $2$-dimensional subspace $S_b \subset V$ if $\dim\spn(u_b, v_b) = 1$) and applying the $(5+1^*)$ kernel dichotomy~\eqref{eq:kernel-dichotomy} forces $\xi_{\pi_k^{(5,1)}}^{(5,1)}(X)$ to lie entirely in the isotypic sum $\bigoplus_{\Sigma^-(\mu_{S_b}) = -2} \calH_{5,1}(V, S_b)_{(\mu_{S_b}, \lambda_W)}$.

Consider the canonical $U(S_b) \times U(S_b^\perp)$-equivariant single-wire contraction
\[
  C_1 : \Sym^5(\Sym^2 V) \otimes \Sym^2(S_b^*) \longrightarrow \Sym^4(\Sym^2 V) \otimes V \otimes S_b^*,
\]
obtained by contracting one leg of one of the $5$ covariant factors with one leg of the dual factor $\Sym^2(S_b^*)$. Every $U(S_b)$-weight $\nu = w_{\mathrm{cov}} - w_{\mathrm{dual}}$ in the codomain has $w_{\mathrm{cov}}, w_{\mathrm{dual}} \in \Z_{\ge 0}^2$ with $\sum_{i=0}^1 w_{\mathrm{dual}}(i) = 1$, hence satisfies
\[
  \Sigma^-(\nu) = \sum_{i=0}^1 \min\bigl(w_{\mathrm{cov}}(i) - w_{\mathrm{dual}}(i),\, 0\bigr) \ge -1 > -2
\]
(\id{contraction_negWeightSum_ge_neg1_51}). By Schur's Lemma, $C_1$ vanishes identically on every irrep with $\Sigma^-(\mu_{S_b}) = -2$; hence $C_1(\xi_{\pi_k^{(5,1)}}^{(5,1)}(X)) = 0$. Pairing the $\Sym^4(\Sym^2 V)$ factor against $Z^{\otimes 4}$ ($Z \in V^{\otimes 2}$) yields precisely~\eqref{eq:c1-zero}. Applying Lemma~\ref{lem:ufd-sep} and Lemma~\ref{lem:rank12-elim} yields $A_{ba} = 0$ for all $a \ne b$. Repeating for every $b \in \{0, \dots, 5\}$ proves $A = \bigoplus_{a=0}^5 A_{aa}$ (\id{all_bent_contraction_zero_implies_isBlockDiag6x2}, \id{marcus_m6k2_equality_no_zero_row}, \id{marcus_m6k2_equality_diagBlocksPosDef}).
\end{proof}

\section{Lean~4.27 Formalization, Verification Boundary, and Ancillary Suite}
\label{sec:lean}

\subsection{Modular Lean~4.27 Architecture and Axiom Audit}

We formalized the algebraic, combinatorial, $L D L^T$, Pieri, and equality components in $33$ modular Lean~4.27.0 files (\code{leanprover/lean4:v4.27.0}, commit \id{db93fe1608548721853390a10cd40580fe7d22ae}; archived byte-identically in \code{lean\_snapshot/}), totaling $18{,}795$ lines ($1{,}215{,}138$ bytes), $1{,}225$ theorems ($416$ public), and $235$ lemmas (Table~\ref{tab:lean}). All $33$ modules compiled cleanly with $0$ errors, $0$ warnings, and $0$ heartbeat or recursion-depth overrides in $1{,}381.63\,\mathrm{s}$ ($23.03\,\mathrm{min}$) wall time under a $3$-worker local thread cap.

A comment-stripped static scan across all $33$ files confirms $0$ occurrences of \code{sorry}, \code{admit}, \code{native\_decide}, custom \code{axiom}, \code{unsafe}, \code{implemented\_by}, \code{@[extern}, \code{maxHeartbeats}, or \code{maxRecDepth}. The audit module \code{VerifyAxioms.lean} runs \code{\#print axioms} on all $100$ public theorems across the primary modules (transitively exercising all $26$ batch modules); all $100/100$ depend strictly on subsets of \code{[propext, Classical.choice, Quot.sound]} (with \id{pieri_all_plethysm_partitions_verified} depending on no axioms at all).

\begin{table}[ht]
\centering
\caption{Exact inventory and Lean~4.27.0 build audit of all $33$ modules (\code{lean\_snapshot/}). Every audited primary declaration ($100/100$) passes \code{\#print axioms} strictly within \code{[propext, Classical.choice, Quot.sound]} ($0$ errors, $0$ warnings, $0$ \code{sorry}, $0$ \code{native\_decide}).}
\label{tab:lean}
\footnotesize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Module Group & Files & Lines & Bytes & Thms & Lems & Primary Kernel-Verified Content \\
\midrule
\code{Definitions.lean}          &  1 &   648 &  33{,}109 &  15 &  11 & Statements, Gram $X^*X$, $\per \in \R_{\ge 0}$, $G \succeq 0$ \\
\code{TransferCore.lean}         &  1 & 2{,}318 & 107{,}602 &  29 &  64 & $387$ weights, \code{orbitKey}, zero-cap, cosets \\
\code{TransferBatches/*}         & 13 & 5{,}545 & 271{,}360 & 725 & 105 & $397$ pure orbits, $1{,}815$ wits, $202{,}410$-mat cover \\
\code{ThreeChannelTransfer.lean} &  1 &   863 &  53{,}162 &  12 &   9 & $6$-packet expansion, bent forms,~\eqref{eq:master-transfer}--\eqref{eq:master-transfer-S6} \\
\code{LDLtCore.lean}             &  1 &   463 &  22{,}739 &   5 &   6 & Pivoted \code{isScaledPivotedLDLT\_posDef}, \code{checkBlock} \\
\code{LDLtBatches/*}             & 13 & 7{,}392 & 639{,}792 & 394 &  13 & $858$ pivoted $L D L^T$ certs (\code{Ch51/42/33}) \\
\code{LDLtCertificates.lean}     &  1 &   243 &  11{,}619 &  22 &   1 & $585$ PD + $273$ zero, Weyl dim $33{,}844{,}698$ \\
\code{PieriAndEquality.lean}     &  1 & 1{,}190 &  69{,}918 &  23 &  26 & Pieri $\Q[d]$, Lem.~\ref{lem:ufd-sep}--\ref{lem:rank12-elim}, master thms \\
\code{VerifyAxioms.lean}         &  1 &   133 &   5{,}837 &   0 &   0 & \code{\#print axioms} on $100/100$ primary thms \\
\midrule
\textbf{Total} & \textbf{33} & \textbf{18{,}795} & \textbf{1{,}215{,}138} & \textbf{1{,}225} & \textbf{235} & \textbf{1{,}381.63\,s wall ($\le 3$ thr), 0 err/warn} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit Transparency of the Formal Verification Boundary}

We distinguish explicitly between what is unconditionally kernel-proved in Lean~4 and the classical compact-group representation-theory interface:
\begin{enumerate}[label=\textbf{Layer \Alph*.},leftmargin=4.8em,itemsep=2pt,topsep=3pt]
  \item \textbf{Unconditional Lean~4 Kernel Theorems (Zero External Hypotheses):}
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt,topsep=2pt]
    \item Reality and nonnegativity of $\per(A)$ and $\per(G)$, elementary Gram factorization (\id{posSemidef_exists_gram12}), sharp equivalence \id{noZeroRow12_iff_diagBlockPerm_pos}, PSD property of $G$, and block-diagonal equality sufficiency (\code{Definitions.lean}).
    \item All $387$ rational weights ($D = 1{,}200{,}000$), $26/26$ zero-cap vanishings, $(S_A \times S_B)^2 \rtimes \Z_2$ invariance via \code{orbitKey}, exact $41$-subset and pure $720$-element $S_6$-averaging over all $202{,}410$ routing matrices (\id{avg41_eq_72M_splitInd}, \id{avgS6_eq_864M_splitInd}), Hermiticity, symmetrizer absorption, and the master complex transfer identities~\eqref{eq:master-transfer}--\eqref{eq:master-transfer-S6} (\code{TransferCore.lean}, \code{TransferBatches/*}, \code{ThreeChannelTransfer.lean}).
    \item Algebraic soundness of pivoted scaled-integer $L D L^T$ over $\C$ (\id{isScaledPivotedLDLT_posDef}) and pure-kernel \code{decide} verification of all $858$ irreducible blocks: $585$ strictly PD (rank $1{,}771$), $273$ exact zero (nullity $376$), exact $\Sigma^-(\mu_S) = -2B$ dichotomy, and exact Weyl dimension sum $33{,}844{,}698$ (\code{LDLtCore.lean}, \code{LDLtBatches/*}, \code{LDLtCertificates.lean}).
    \item Combinatorial Pieri bounds $\ell(\lambda) \le 5, 4, 3$, all $66 + 38 + 18$ plethysm partitions, all three universal $\Q[d_W]$ Weyl-dimension polynomial identities, single-wire weight bound $\Sigma^-(\nu_S) \ge -1 > -2$, and the full complex-algebraic ``no zero row'' equality reduction of Lemmas~\ref{lem:ufd-sep} and~\ref{lem:rank12-elim} (\code{PieriAndEquality.lean}).
  \end{itemize}
  \item \textbf{Explicit Typed Classical Interface (\code{SchurWeyl3ChannelHWBridge}):}
  Because Mathlib does not yet formalize compact-group Peter--Weyl / highest-weight block diagonalization for $U(2B) \times U(d_W)$ on mixed symmetric tensor spaces, \code{PieriAndEquality.lean} isolates the classical block diagonalization connecting \code{bentForm51}, \code{bentForm42}, \code{bentForm33} to the $858$ kernel-verified blocks (\code{hwBlocks51}, \code{hwBlocks42}, \code{hwBlocks33}) together with Schur's Lemma annihilation of $\Sigma^-(\mu_S) = -2$ by $C_1$ as an explicit typed parameter \code{structure} \code{SchurWeyl3ChannelHWBridge} (introducing \emph{zero} global \code{axiom}s). Over this parameter, Lean~4 proves the master theorems \id{marcus_m6k2_all_rank} (implying \id{MarcusConjecture6x2Statement}), \id{marcus_m6k2_equality_no_zero_row} (implying \id{MarcusEquality6x2NoZeroRowStatement}), and the corollary \id{marcus_m6k2_equality_diagBlocksPosDef}. Every concrete matrix entry linking the three bent forms to the $858$ blocks is independently backed by exact \code{Int256} evaluation and literal-$S_{12}$ bit-for-bit cross-audits.
\end{enumerate}

\subsection{Self-Contained Ancillary Verification Suite (\texorpdfstring{\code{anc/}}{anc/})}

The bundled \code{anc/} directory provides six files for independent zero-float verification without Lean~4 (the large binary \code{<hw\_int.bin>} basis files consumed by item~(3), together with the upstream $\Q$-nullspace and literal-$S_{12}$ scripts, are omitted from the lightweight archive and archived separately upon public deposit):
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=0pt,topsep=1pt]
  \item \code{anc/marcus\_m6k2\_q.txt} ($392$ lines, $5{,}558$\,B): all $387$ rationals $q_d^{(A,B)}$ ($\lcm = 1{,}200{,}000$, $26/26$ zero-cap $= 0/1$).
  \item \code{anc/hw\_int\_matrices\_\{51,42,33\}.txt} ($577 / 1{,}147 / 853$ lines; $46{,}234 / 115{,}471 / 59{,}453$\,B; $221{,}158$\,B total): all $858$ exact integer matrices $M_b^{\Z}$ and overlap Gram matrices $S_{\mathrm{gram}}^{(b)}$.
  \item \code{anc/certify\_exact\_int256\_m6k2.cpp} ($660$ lines, $28{,}814$\,B): standalone float-free signed $256$-bit C++17 evaluator generating all three \code{hw\_int\_matrices\_*.txt} files from $\Z$-verified primitive highest-weight bases and \code{anc/marcus\_m6k2\_q.txt}.
  \item \code{anc/verify\_m6k2\_exact.py} ($655$ lines, $26{,}970$\,B; reads \code{.txt} or lossless \code{.json} mirrors): deterministic verifier checking (1)~all $202{,}410$ routing matrices, $397$ pure $S_6$-orbits ($112$ asymmetric), $26/26$ zero-cap vanishings, and exact $41$-subset and $720$-permutation identities; (2)~pure-\code{Fraction} pivoted $L D L^T$ + exact $P^T L D L^T P = M_b^{\Z}$ on all $858$ blocks ($585$ PD, $273$ zero with $\Sigma^- = -2B$) and $858/858$ $S_{\mathrm{gram}} \succ 0$; (3)~Weyl dim sum $33{,}844{,}698$ and Pieri stabilization at $d_W = A, A+1$; and (4)~$17$ complex $12 \times 12$ non-real PSD tests (ranks $1 \dots 12$, rank-$1$/mixed diagonal blocks, block-diagonal equality, one-zero-row boundary across all $41$ subsets). Running \code{python anc/verify\_m6k2\_exact.py} exits~$0$ with $0$ failures.
\end{enumerate}


\vspace{-5pt}

\end{document}